\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\ab}{\{a,b\}}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\inv}{\mathcal{M}}
\newcommand{\s}[1]{\mathtt{#1}}

\newcommand{\ii}{\mathrm{i}}

\title[Frequency one half or a 2-adic odometer]{Frequency one half or a 2-adic odometer:\\ a dichotomy for smooth sequences}
\author{Johnny Paglino}

\date{January 2027}

\begin{document}

\begin{abstract}
A sequence over two positive integers is smooth if one can pass to its sequence of run lengths
again and again without leaving the alphabet. Let the two letters have an odd sum, as for $\{1,2\}$,
the alphabet of the Kolakoski sequence. We prove a dichotomy for the shift space $X$ of two-sided
smooth sequences. Either some ergodic shift-invariant probability measure on $X$ is invariant under
exchange of the letters, and then there are smooth sequences in which both letters have frequency
exactly $1/2$. Or every ergodic measure on $X$ has all eigenvalues $\exp(2\pi\ii/2^k)$, and so has
the $2$-adic odometer as a measurable factor. Hence a single ergodic measure
without one of these eigenvalues would give smooth sequences in which both letters have frequency exactly $1/2$. Over $\{1,b\}$ with $b\equiv8\pmod{16}$ the first case
holds, and we give an explicit morphic example. Which case holds over $\{1,2\}$ is open, and neither
case decides the letter frequency in the Kolakoski sequence itself.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Smooth sequences}
Let $a\ne b$ be positive integers and let $x\in\ab^{\Z}$ have only finite runs (maximal blocks of
equal letters). Its \emph{derivative} $\Delta x$ is the two-sided sequence of its run lengths, where
the run that contains site $0$ has index $0$. The sequence $x$ is \emph{smooth} if
$\Delta x,\Delta^2x,\dots$ can be formed without end and all lie in $\ab^{\Z}$. Let $X$ be the set of
all smooth sequences. For $\ab=\{1,2\}$ these are the sequences around the Kolakoski
sequence $K=1221121221\dots$, which equals its own sequence of run lengths~\cite{Oldenburger,Kolakoski}.

Let $S$ be the shift, $(Sx)_n=x_{n+1}$. For a letter $c$ let $\ov c$ be the other letter, and let $C$ be
the exchange of the letters, $(Cx)_n=\ov{x_n}$. The set $X$ is compact, not empty, and invariant under $S$,
$S^{-1}$ and $C$ (Section~\ref{sec:rows}). A \emph{measure on $X$} is always an $S$-invariant Borel
probability measure on $X$. We write $C_*\mu$ for the image of $\mu$ under $C$.

Keane~\cite{Keane} asked whether the letter $2$ has frequency $1/2$ in $K$. This is open. It is then natural
to ask the same for other smooth sequences, and for typical ones. If an \emph{ergodic} measure on $X$ is invariant
under $C$, then both letters have frequency exactly $1/2$ in almost every sequence, by the ergodic
theorem. Measures with $C_*\mu=\mu$ always exist: take $\frac12(\mu+C_*\mu)$. The point is the
ergodicity. We show what stands in the way when $a+b$ is odd: if no such ergodic measure exists, then every
ergodic measure on $X$ has a very rigid arithmetic structure.

\subsection{The dichotomy}
Let $\mu$ be an ergodic measure on $X$. A number $\lambda\in\C$ is an \emph{eigenvalue} of $\mu$ if there is a
measurable $f\colon X\to\C$, $f\ne0$, with $f(Sx)=\lambda f(x)$ for $\mu$-almost every $x$. A measurable
$r\colon X\to\Z/2^k$ is a \emph{coboundary} if $r(x)=H(Sx)-H(x)$ almost everywhere for some
measurable $H\colon X\to\Z/2^k$.

For $y\in X$ and a letter $c$ let $E_c(y)$ be the sequence whose run number $i$ has the length $y_i$, whose run
number $0$ begins at site $0$ and has the letter $c$, and whose letters alternate from run to run. Then
$E_c(y)\in X$ and $\Delta(E_c(y))=y$. For a \emph{state} $s=(s_1,\dots,s_k)\in\ab^k$ put
\begin{equation}\label{eq:Es}
  E_s(y)=E_{s_k}(\dots E_{s_2}(E_{s_1}(y))\dots).
\end{equation}
We think of $y$ as a row and of $E_{s_1}(y)$, $E_{s_2}(E_{s_1}(y)),\dots$ as the $k$ rows below it. All of them
begin a run at the origin, and $s_1,\dots,s_k$ are their letters there. Now move the origin of $y$ one site to
the right. In each of the $k$ rows below, the origin then moves across the piece produced by the letter $y_0$, and
the letter at the new origin may be different. So $s$ changes to a new state that depends only on $s$ and $y_0$. We
call it $g_k(y_0)s$; the formal definition is in Section~\ref{sec:cross}. Each $g_k(c)$ is a permutation of
$\ab^k$.

\begin{theorem}\label{thm:main}
Let $a+b$ be odd. Then exactly one of the following two statements is true.
\begin{itemize}
\item[\textup{(i)}] There is an ergodic measure $\mu$ on $X$ with $C_*\mu=\mu$.
\item[\textup{(ii)}] For every ergodic measure $\mu$ on $X$ and every $k\ge1$:
  \begin{itemize}
  \item[\textup{(a)}] there are $2^k$ measurable maps $F\colon X\to\ab^k$ with $F(Sy)=g_k(y_0)F(y)$ for
  $\mu$-almost every $y$, and at almost every $y$ their values are the $2^k$ different states;
  \item[\textup{(b)}] $\exp(2\pi\ii/2^k)$ is an eigenvalue of $\mu$;
  \item[\textup{(c)}] the function $r$ with $r(x)=1$ if $x_0=b$ and $r(x)=0$ if $x_0=a$ is a coboundary mod
  $2^k$. So for some measurable $H\colon X\to\Z/2^k$, the number of letters $b$ in $x_0\dots x_{n-1}$ is
  $H(S^nx)-H(x)$ mod $2^k$ for all $n\ge1$ and almost every $x$.
  \end{itemize}
\end{itemize}
In case \textup{(i)}, for $\mu$-almost every $x$ both letters have frequency exactly $1/2$, to the right and to
the left. In case \textup{(ii)}, for every ergodic $\mu$, the system $(X,\mu,S)$ has the $2$-adic odometer as a
measurable factor.
\end{theorem}

The $2$-adic odometer is the map $z\mapsto z+1$ on the $2$-adic integers with Haar measure. Part (a) says that in
case (ii) a typical row knows all the letters below it: every choice of states, carried along the sequence, is at
each place a function of the sequence.

\begin{corollary}\label{cor:main}
Let $a+b$ be odd. Statement \textup{(i)} holds in each of these cases:
\begin{itemize}
\item[\textup{(a)}] some ergodic measure on $X$ lacks one of the eigenvalues $\exp(2\pi\ii/2^k)$, $k\ge1$; for
instance, some measure on $X$ is weakly mixing, or totally ergodic (all powers $S^n$, $n\ge1$, are ergodic);
\item[\textup{(b)}] $X$ has only countably many ergodic measures; for instance, $X$ is uniquely ergodic.
\end{itemize}
So in case \textup{(ii)} $X$ has uncountably many ergodic measures.
\end{corollary}

In (a) the measure that lacks the eigenvalue need not itself be invariant under $C$; an example is in
Remark~\ref{rem:mux}.

\subsection{An explicit example}
For some alphabets we can write down a sequence as in (i). We need one-sided sequences for this. A sequence
$x_0x_1x_2\dots$ over $\ab$ is smooth if its run lengths can be taken again and again without leaving the
alphabet, the first run included. We keep the notation $\Delta$, $E_c$ and $E_s$. A bar denotes the
exchange of the letters. A sequence is \emph{morphic} if it is the image, under a substitution, of a fixed point of a
substitution. It is \emph{linearly recurrent} if there is an $L$ such that each of its factors of length at least
$Ln$ contains all its factors of length $n$, for every $n\ge1$. A letter has the \emph{uniform frequency} $f$ if its
share in the factors of length $n$ tends to $f$ uniformly as $n\to\infty$.

Let $b$ be divisible by $8$. There is exactly one sequence $x$ over $\{1,b\}$ that starts with $b$, whose derivative
$y=\Delta x$ starts with $1$, and that satisfies $\Delta^2x=x$ \cite[Theorem~1]{P}. In $x$ the letter $b$ has a
uniform frequency less than $1/2$. Three rows below the exchanged sequence $\ov x$ the balance is exact if $b/8$ is
odd.

\begin{theorem}\label{thm:example}
Let $b\equiv8\pmod{16}$, let $x$ and $y=\Delta x$ be as above, let $s\in\{1,b\}^3$ be any state, and let
$z=E_s(\ov x)$ or $z=E_s(\ov y)$.
\begin{itemize}
\item[\textup{(a)}] The sequence $z$ is smooth, morphic and linearly recurrent.
\item[\textup{(b)}] A word occurs in $z$ if and only if its exchange occurs in $z$. Both letters have in $z$ the
uniform frequency exactly $1/2$.
\item[\textup{(c)}] The two-sided sequences whose factors all occur in $z$ form a closed subset of $X$ that is
invariant under $S$ and $C$ and carries exactly one $S$-invariant probability measure. This measure is ergodic
and invariant under $C$. So statement \textup{(i)} of Theorem~\ref{thm:main} holds over $\{1,b\}$.
\end{itemize}
\end{theorem}

For $b=8$ two of these sequences begin as follows, with exponents for repeated letters:
\begin{align*}
  E_{(1,1,1)}(\ov x)&=1\,8^8\,1^8\,8^8\,1^8\,8^8\,1^8\,8^8\,1^8\,8\,1\,8\,1\,8\,1\,8\,1\ldots,\\
  E_{(1,1,1)}(\ov y)&=1\,8^8\,1\,8^8\,1\,8^8\,1\,8^8\,1\,8\,1\,8\,1\,8\,1\,8\,1^8\,8^8\ldots.
\end{align*}

\subsection{What this gives for \texorpdfstring{$\{1,2\}$}{\{1,2\}}, and what stays open}\label{sec:open}
\begin{itemize}
\item \emph{Over $\{1,2\}$ we do not know which case holds.} Case (i) would follow if one ergodic measure on $X$ had
no eigenvalue $-1$, or no eigenvalue $\ii$, and so on. It would also follow from the ergodicity of the measure that
Dekking~\cite{Dekking} constructed: it is invariant under $C$. Dekking conjectured that it is the only measure on $X$.
As far as we know, its ergodicity is open.
\item \emph{The two cases are not ``frequency $1/2$ or not''.} The frequency $1/2$ is not excluded in case (ii): nothing
proved here prevents an ergodic measure from giving both letters the mass $1/2$ without being invariant under $C$.
\item \emph{Nothing follows for the frequency of $2$ in the Kolakoski sequence $K$.} In case (i) the symmetric
measure may give mass $0$ to the orbit closure of $K$ (here the set of two-sided sequences whose factors all occur in
$K$), and a statement on almost every point says nothing about one
given point. In case (ii) the eigenvalues are also present for the ergodic measures on the orbit closure of $K$, but this gives
neither the existence nor the value of a frequency in $K$.
\item \emph{Other alphabets.} For $b\equiv8\pmod{16}$ case (i) holds over $\{1,b\}$. We do not know the answer for
any other pair with odd sum. Over $\{1,8k\}$ with $k$ even, infinitely many ergodic measures are
known~\cite[Theorem~B]{MWW2}. By Corollary~\ref{cor:main} there are uncountably many of them, or one of the ergodic
measures is invariant under $C$.
\end{itemize}

\subsection{The work of Mitchell, Walton and Whittaker}\label{sec:mww}
On 30 December 2026 Mitchell, Walton and Whittaker published a preprint~\cite{MWW2} on smooth sequences over
$\{1,8n\}$. It overlaps with our example, not with the dichotomy. We state the relation exactly. We assume that
the two works are independent.

\emph{Common to both.} They prove for odd $n$ that a sequence $\varrho_a^4(z)$, with $a=1$, generates a minimal uniquely ergodic
subshift that is invariant under exchange of the letters, so that both letters have frequency
$1/2$~\cite[Theorem~5.1]{MWW2}. This is the case $z=E_{(1,1,1)}(\ov x)$ of our Theorem~\ref{thm:example}: the right
half of their sequence \emph{is} our sequence, and the two subshifts and measures are the same
(Proposition~\ref{prop:same}). Their sequences $z$ and $\varrho_b(z)$ themselves have the right halves $y$ and $x$. So their
example with unequal frequencies~\cite[Theorem~4.1]{MWW2} comes from the same pair $x,y$ as the one in~\cite{P}. Theorem~\ref{thm:example} was made public in the
note described in Section~\ref{sec:availability} on 23 December 2026, and the paper~\cite{P} appeared on 27
December 2026.

\emph{Different proofs.} Both proofs add one bit to a primitive substitution to follow a parity~\cite[Proposition~2.7]{MWW2}. The proofs
differ in how the symmetry is shown. Mitchell, Walton and Whittaker prove that $\varrho_a^3(z)$ contains arbitrarily long squares of odd root length, and use the
criterion~\cite[Proposition~2.4]{MWW2} that a minimal subshift $M$ of $X$ is invariant under $C$ if and only if $S^2$ is
minimal on its derived subshift. This criterion is a topological counterpart of Lemma~\ref{lem:lifts} below. We show
that the larger substitution is primitive on all $48$ pairs of a symbol and a bit, so that the exchange permutes its fixed
points. Our proof treats all eight
states, below $\ov x$ and below $\ov y$.

\emph{Only in their paper.} They prove that $X$ has infinitely many minimal subsystems over $\{1,8n\}$ for every $n$,
and that $X$ is topologically transitive for odd $n$, so that any two smooth words can be joined. For odd $n$ they also
show that the subshifts of $\varrho_a^{4+i}(z)$, $i\ge0$, are all invariant under exchange of the
letters~\cite[Lemma~6.2]{MWW2}. So there are infinitely many ergodic measures as in~(i), while
Theorem~\ref{thm:example} gives only those of one row. They also prove that
the Kolakoski sequence over $\{1,8n\}$ is not uniformly recurrent, or its letters have frequencies different from
$1/2$. They call this last theorem a dichotomy too; it is a different statement.

\emph{Only here.} Theorem~\ref{thm:main} and Corollary~\ref{cor:main} hold for all $a+b$ odd, in particular for
$\{1,2\}$. Eigenvalues and odometers of invariant measures do not occur in~\cite{MWW2}.

\subsection{Other earlier work}
Shift spaces of smooth sequences go back to Dekking~\cite{Dekking}; Sing~\cite{Sing} extended the measure
of~\cite{Dekking} to all alphabets. The permutations $g_k(w)$ below generate the run-length decoding groups of
MacAulay~\cite{MacAulay}, who also has Lemma~\ref{lem:div} and Corollary~\ref{cor:hom}.

Over $\{1,2\}$ Mitchell, Walton and Whittaker proved before that $X$ is chain mixing, and that it therefore has no
odometer as a topological factor~\cite[Theorem~A]{MWW1}. This does not contradict (ii). There the factor map is only
measurable, is defined almost everywhere, and depends on $\mu$. What follows is that it cannot come from
one continuous map on $X$.

Cassaigne and Henry~\cite[Conjecture~1.20]{CH2} conjectured that the language of the smooth words is uniquely ergodic if $a+b$ is
odd; see also~\cite{CH1} and the thesis of Henry~\cite{Henry}. This fails over $\{1,8k\}$ by~\cite{P}
and~\cite{MWW2}. Over $\{1,2\}$ it is open and would give case (i). Della
Corte~\cite{DellaCorte} gives other sufficient conditions for the frequency $1/2$ in $K$, in terms of parities.

If $a+b$ is even, the answer is known and different. There $-1$ is an eigenvalue of every ergodic measure on $X$: if
$j(x)$ is the distance from site $0$ to the start of its run, then $(-1)^{j(x)}$ changes its sign at each step when
both letters are even, and so does $(-1)^{j(x)}$ times the sign of the letter $x_0$ when both are odd. By
Lemma~\ref{lem:lifts}, (i) is then false. Over two even letters all smooth sequences have the
frequency $1/2$ \cite[Theorem~1.42]{CH2}. Over $\{1,3\}$ Jamet, Marcovici, Poirier and de la Rue~\cite{JMPR} divide
$X$ into uniquely ergodic subshifts.

New here, to our knowledge, are Proposition~\ref{prop:sections}, which goes from the eigenvalue $-1$ of all
ergodic measures to all states at all depths, and with it the dichotomy. Our search of the literature was
not exhaustive.

\subsection{Overview of the proof}\label{sec:overview}
The proof has three steps.

\emph{Step 1: one row.} Let $y$ be the derivative of $x$. To know $x$ from $y$ one needs one more letter, say that of
run number $0$. Moving along $y$ by one site changes this letter. So an ergodic measure for $y$ gives one symmetric ergodic
measure for $x$, unless there is a function of $y$ that changes its sign at every step, that is, unless
$-1$ is an eigenvalue for $y$ (Lemma~\ref{lem:lifts}).

\emph{Step 2: all rows.} Suppose that (i) fails. Then \emph{every} ergodic measure on $X$ has the eigenvalue $-1$. We
apply this to the row $y$, then to the row below it, and so on. Each time the eigenfunction determines one
more letter. So all letters at which the rows below $y$ start are functions of $y$
(Proposition~\ref{prop:sections}).

\emph{Step 3: arithmetic.} The states of $2k$ rows know more than letters. If $a+b$ is odd, then the permutation of
the states of $2k$ rows that belongs to a word $w$ determines the sum of the letters of $w$ mod $2^k$ (Lemma~\ref{lem:div}, due to
MacAulay). So the run lengths are a coboundary mod $2^k$, and the position inside the run, corrected by this coboundary,
is a clock mod $2^k$ that runs for ever. This clock is the eigenfunction for $\exp(2\pi\ii/2^k)$.

\section{Rows and measures}\label{sec:rows}

Put $M=\max(a,b)$. In this section $a\ne b$ are any positive integers.

\emph{$X$ is compact, and invariant under $S$, $S^{-1}$ and $C$.} Runs in $X$ have length at most $M$. So a limit of points of
$X$ has only runs of length $a$ or $b$, and near the origin its derivative is the limit of the derivatives. Repeat
this for all derivatives. The invariance is clear. \emph{$X$ is not empty.} Start with any sequence over $\ab$ and form $n$ times
a sequence with prescribed run lengths. The result has $n$ derivatives over $\ab$. Take a limit point as
$n\to\infty$.

Let $B=\{x\in X:x_{-1}\ne x_0\}$ be the set of points with a run start at site $0$. The map $(y,c)\mapsto E_c(y)$ is
a homeomorphism from $X\times\ab$ onto $B$, with the inverse $x\mapsto(\Delta x,x_0)$. The first return time of $E_c(y)$ to
$B$ is $y_0$, and
\begin{equation}\label{eq:step}
  S^{y_0}E_c(y)=E_{\ov c}(Sy).
\end{equation}
So in these coordinates the first return map on $B$ is $T(y,c)=(Sy,\ov c)$. Every orbit in $X$ meets $B$ in both
directions, with gaps at most $M$.

\emph{Derivative of a measure.} Let $\mu$ be a measure on $X$. Then $\mu(B)\ge1/M$. Let $m$ be the law of
$(\Delta x,x_0)$ when $x$ is drawn from $\mu(\,\cdot\mid B)$. It is $T$-invariant. Its first marginal is called
$D_*\mu$. It is a measure on $X$, the law of the row above $x$ \emph{seen from a run start} of $x$. If
instead $x$ is drawn from $\mu$, so that site $0$ is a typical site of $x$, then $\Delta x$ has a law with density
$y_0/E[y_0]$ with respect to $D_*\mu$, because a run of length $y_0$ contains $y_0$ sites. Here $E$ is the mean under
$D_*\mu$. The density lies between $1/M$ and $M$. So the two laws have the same null sets, and only null sets will be
carried from one to the other.

\emph{Lifts.} Conversely let $m$ be a $T$-invariant probability measure on $X\times\ab$. Choose $(y,c)$ with density
$y_0/E_m[y_0]$ with respect to $m$, and then $j$ uniformly in $\{0,\dots,y_0-1\}$. The law $\mu$ of $S^jE_c(y)$ is a
measure on $X$, a tower with the roof $y_0$ over $T$, and $m$ is recovered from $\mu$ as above. So
$\mu\leftrightarrow m$ is a bijection, and $\mu$ is ergodic if and only if $m$ is ergodic for $T$. In particular,
\begin{equation}\label{eq:Derg}
  \text{if $\mu$ is ergodic, then $D_*\mu$ is ergodic,}
\end{equation}
because $D_*\mu$ is a factor of $m$. An ergodic $\mu$ with $D_*\mu=\theta$ is called a \emph{lift} of $\theta$. The
exchange $C$ acts on $X\times\ab$ as $(y,c)\mapsto(y,\ov c)$.

\begin{lemma}\label{lem:lifts}
Let $\theta$ be an ergodic measure on $X$.
\begin{itemize}
\item[\textup{(a)}] If $-1$ is not an eigenvalue of $\theta$, then $\theta$ has a lift $\mu$ with $C_*\mu=\mu$.
\item[\textup{(b)}] If $-1$ is an eigenvalue of $\theta$, then $\theta$ has exactly two lifts. They are different,
and $C$ exchanges them.
\end{itemize}
So an ergodic measure $\mu$ on $X$ satisfies $C_*\mu=\mu$ if and only if $-1$ is not an eigenvalue of $D_*\mu$.
\end{lemma}

\begin{proof}
Put $\eps(a)=-1$ and $\eps(b)=1$.

(a) Let $m$ be the product of $\theta$ and the uniform law on $\ab$. It is invariant under $T$ and under $C$. Let
$h(y,c)=h_0(y)+h_1(y)\eps(c)$ be a bounded $T$-invariant function. Then $h_0(Sy)=h_0(y)$ and $h_1(Sy)=-h_1(y)$ almost
everywhere. So $h_0$ is constant, and $h_1=0$ because $-1$ is not an eigenvalue. Hence $m$ is ergodic, and its tower
$\mu$ is ergodic with $C_*\mu=\mu$.

(b) Let $f(Sy)=-f(y)$, $f\ne0$. Then $f^2$ is invariant, hence a nonzero constant. After division by a square root of this
constant, $f=\pm1$. Let $m$ be an ergodic $T$-invariant probability measure with the first marginal $\theta$. The function
$\eps(c)f(y)$ is $T$-invariant, so it is constant, $1$ or $-1$. So $m$ is carried by one of the two graphs
$\eps(c)=f(y)$ and $\eps(c)=-f(y)$, and it is determined by $\theta$ and the graph. Conversely, each graph is
$T$-invariant and carries a copy of $\theta$, which is ergodic. The graphs are disjoint, and $C$ exchanges them.

\emph{Last statement.} If $-1$ is an eigenvalue of $D_*\mu$, then $C_*\mu\ne\mu$ by (b). Suppose that $-1$ is not an
eigenvalue of $D_*\mu$, and let $m$ belong to $\mu$. Let $u(y)$ be the conditional mean of $\eps(c)$ given $y$ under
$m$. As $m$ is $T$-invariant, $u(Sy)=-u(y)$ almost everywhere, so $u=0$. Hence $c$ is uniform and independent of $y$.
So $m$ is the product measure of (a), and $C_*\mu=\mu$.
\end{proof}

\section{Crossing a word, and divisibility}\label{sec:cross}

For a finite word $w$ over $\ab$ and a letter $c$ let $I_c(w)$ be the word with the run lengths $w_1,w_2,\dots$, the first
letter $c$ and alternating letters. So $|I_c(w)|=\Sigma w$, the sum of the letters of $w$.

\emph{Definition.} Let $w$ be a word and $s=(s_1,\dots,s_k)$ a state. Put $W_0=w$ and $W_j=I_{s_j}(W_{j-1})$. The $j$-th
entry of the state $g_k(w)s$ is $s_j$ if $|W_{j-1}|$ is even, and $\ov{s_j}$ if it is odd.

The word $W_j$ is the piece of the $j$-th row that lies below $w$. The letter changes at the end of each run, and
$|W_{j-1}|$ is the number of runs of $W_j$. So, for $w=y_0\dots y_{n-1}$, \eqref{eq:step} gives by induction on $k$
\begin{equation}\label{eq:cross}
  S^{|W_k|}E_s(y)=E_{g_k(w)s}(S^ny).
\end{equation}
Three facts follow from the definition.
\begin{itemize}
\item $I_c(ww')=I_c(w)I_{c'}(w')$, where $c'=c$ if $|w|$ is even and $c'=\ov c$ if $|w|$ is odd. By induction
$g_k(ww')=g_k(w')g_k(w)$, and $g_k(w)$ is a permutation.
\item The first $j$ entries of $g_k(w)s$ are $g_j(w)(s_1,\dots,s_j)$.
\item We have
\begin{equation}\label{eq:trivial}
  g_{k+1}(w)=1\iff |w|\text{ is even},\ g_k(I_a(w))=1\text{ and }g_k(I_b(w))=1 .
\end{equation}
\end{itemize}

\begin{lemma}[MacAulay]\label{lem:div}
Let $a+b$ be odd, $k\ge0$, and let $w$ be a word over $\ab$ with $g_{2k}(w)=1$. Then $2^k$ divides $\Sigma w$.
\end{lemma}

The homomorphism $\Lambda$ of Corollary~\ref{cor:hom} below is the restriction of MacAulay's $\psi_{2k}$
\cite[Definition~10, Theorems~1(b) and 2(b)]{MacAulay}. We include a direct proof.

\begin{proof}
We use induction on $k$. For $k=0$ there is nothing to prove. Suppose that the lemma holds for $k$, and let
$g_{2k+2}(w)=1$.

\emph{Step 1.} Let $v$ be a word with $g_{2k+1}(v)=1$. Let $O$ and $P$ be the sums of the letters of $v$ at the odd and at
the even places. By \eqref{eq:trivial} and the case $k$, $2^k$ divides
$\Sigma(I_a(v))=aO+bP$ and $\Sigma(I_b(v))=bO+aP$. The determinant of this system is $a^2-b^2=(a-b)(a+b)$, an odd
number. So $2^k$ divides $O$ and $P$.

\emph{Step 2.} Let $v_c=I_c(w)$ for $c=a,b$. By \eqref{eq:trivial}, $g_{2k+1}(v_c)=1$. Let $O_c,P_c$ be the two
sums of Step 1 for $v_c$. They are divisible by $2^k$, so
\[
  \Sigma v_c=O_c+P_c\equiv O_c-P_c\pmod{2^{k+1}} .
\]

\emph{Step 3.} The length $L=|v_a|=|v_b|$ is even, since $g_1(v_c)=1$. The word $v_b$ arises from $v_a$ by exchanging
the letters, so $O_a+O_b=(a+b)L/2=P_a+P_b$. Hence $(O_a-P_a)+(O_b-P_b)=0$. On the other hand
$\Sigma v_a+\Sigma v_b=(a+b)\Sigma w$, since each letter $\ell$ of $w$ gives a run of length $\ell$ whose letter is $a$ in
one of the two words and $b$ in the other. So $(a+b)\Sigma w\equiv0\pmod{2^{k+1}}$, and $a+b$ is odd.
\end{proof}

\begin{corollary}\label{cor:hom}
Let $a+b$ be odd, and let $G_{2k}$ be the finite group generated by the permutations $g_{2k}(a)$ and $g_{2k}(b)$. There is a homomorphism
$\Lambda\colon G_{2k}\to\Z/2^k$ with $\Lambda(g_{2k}(a))=a$ and $\Lambda(g_{2k}(b))=b$.
\end{corollary}

\begin{proof}
As $G_{2k}$ is finite, each of its elements is $g_{2k}(w)$ for some word $w$. Put
$\Lambda(g_{2k}(w))=\Sigma w$ mod $2^k$. This is well defined: let $g_{2k}(w)=g_{2k}(w')$, and choose $v$ with
$g_{2k}(v)=g_{2k}(w)^{-1}$. By Lemma~\ref{lem:div}, $\Sigma w+\Sigma v\equiv0\equiv\Sigma w'+\Sigma v$. It is a
homomorphism because $\Sigma$ is additive and $\Z/2^k$ is commutative.
\end{proof}

\section{If (i) fails, all states are functions of the sequence}

Let $\theta$ be an ergodic measure on $X$. A \emph{section of depth $k$} over $\theta$ is a measurable
$F\colon X\to\ab^k$ with $F(Sy)=g_k(y_0)F(y)$ for $\theta$-almost every $y$.

\begin{proposition}\label{prop:sections}
Let $a\ne b$ be any positive integers, and suppose that no ergodic measure $\mu$ on $X$ satisfies $C_*\mu=\mu$. Then for
every ergodic measure $\theta$ on $X$ and every $k$ there are $2^k$ sections of depth $k$ over $\theta$ whose values at
$\theta$-almost every $y$ are the $2^k$ different states.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:lifts}(a), $-1$ is an eigenvalue of \emph{every} ergodic measure on $X$. We use induction on $k$. For
$k=0$ there is one state, the empty one.

Let $F$ be a section of depth $k$ over $\theta$. Put $x(y)=E_{F(y)}(y)$, and let $\ell(y)\le M^k$ be the length of the
piece of this row below $y_0$, that is, $|W_k|$ for $w=y_0$ and $s=F(y)$. By \eqref{eq:cross} and the section property,
\begin{equation}\label{eq:piece}
  S^{\ell(y)}x(y)=E_{g_k(y_0)F(y)}(Sy)=x(Sy)\qquad\text{for $\theta$-almost every $y$.}
\end{equation}

Consider the tower with the roof $\ell$ over $(X,\theta,S)$. It is ergodic, since $\theta$ is. By \eqref{eq:piece} the map
$(y,j)\mapsto S^jx(y)$, $0\le j<\ell(y)$, carries the map of the tower to $S$. Let $\eta$ be the image of the normalised
measure of the tower. So $\eta$ is an ergodic measure on $X$. Under $\eta$ site $0$ is typical in the lower row, while
$x(y)$ with $y$ drawn from $\theta$ is seen from the start of a piece. The law of $x(y)$ is absolutely continuous with
respect to $\eta$, with density at most $M^k$. So what holds $\eta$-almost everywhere holds at $x(y)$ for $\theta$-almost
every $y$. As $\eta$ is $S$-invariant, it then also holds at all points $S^jx(y)$, $j\ge0$.

Now $\eta$ has the eigenvalue $-1$. As in the proof of Lemma~\ref{lem:lifts}(b) there is $f=\pm1$ with $f(Sx)=-f(x)$
$\eta$-almost everywhere. Put $A(y)=f(x(y))$. By \eqref{eq:piece}, $A(Sy)=(-1)^{\ell(y)}A(y)$ for $\theta$-almost every
$y$. Let $F'(y)$ be the letter with $\eps(F'(y))=A(y)$. Then $F'(Sy)=F'(y)$ if $\ell(y)$ is even, and it is the other
letter if $\ell(y)$ is odd. By the definition of $g_{k+1}$ this is the rule for the entry number $k+1$ of the state. So
$(F,F')$ and $(F,\ov{F'})$ are two sections of depth $k+1$.

If $F$ runs through the $2^k$ sections of depth $k$, we get $2^{k+1}$ sections of depth $k+1$. At almost every $y$ their
values are different, so they are all the states.
\end{proof}

The measure $\eta$ depends on $\theta$, on $k$ and on $F$. This is why the hypothesis is needed for all ergodic measures
on $X$, and why we get the conclusion for all of them.

\begin{lemma}\label{lem:sum}
Let $a+b$ be odd and suppose that no ergodic measure on $X$ is invariant under $C$. Then for every ergodic measure
$\theta$ on $X$ and every $k\ge1$ there is a measurable $h\colon X\to\Z/2^k$ with
\[
  h(Sy)-h(y)=y_0\pmod{2^k}\qquad\text{for $\theta$-almost every $y$.}
\]
\end{lemma}

\begin{proof}
Number the sections of depth $2k$ from Proposition~\ref{prop:sections} by the elements of $\ab^{2k}$. At almost every $y$
this gives a permutation $\varphi(y)$ of $\ab^{2k}$: it maps a number to the value at $y$ of the section with this number.
Then $\varphi(Sy)=g_{2k}(y_0)\varphi(y)$. So the coset $G_{2k}\varphi(y)$ is an $S$-invariant function of $y$, hence
constant, say $G_{2k}\pi$. Put $\psi(y)=\varphi(y)\pi^{-1}\in G_{2k}$. Then $\psi(Sy)=g_{2k}(y_0)\psi(y)$. With $\Lambda$
from Corollary~\ref{cor:hom} let $h(y)=\Lambda(\psi(y))$. (On the null set where this fails put $h=0$.)
\end{proof}

\section{Proof of the dichotomy}

\subsection{Proof of Theorem \ref{thm:main}}
\emph{\textup{(i)} and \textup{(ii)} exclude each other.} Let $\mu$ be an ergodic measure with $C_*\mu=\mu$. By
\eqref{eq:Derg}, $D_*\mu$ is an ergodic measure on $X$, and by Lemma~\ref{lem:lifts} it does not have the eigenvalue
$-1$. This contradicts (ii)(b) for $k=1$.

\emph{If \textup{(i)} fails, \textup{(ii)} holds.} Let $\mu$ be an ergodic measure on $X$ and $k\ge1$.

(a) This is Proposition~\ref{prop:sections} with $\theta=\mu$.

(b) Let $\theta=D_*\mu$, which is ergodic by \eqref{eq:Derg}, and let $h$ be the function of Lemma~\ref{lem:sum} for
$\theta$. For $x\in X$ let $j(x)$ be the number of sites from the start of the run that contains site $0$ to site $0$,
so that $0\le j(x)<(\Delta x)_0$. Put
\[
  \varphi_k(x)=h(\Delta x)+j(x)\pmod{2^k} .
\]
Lemma~\ref{lem:sum} holds for $D_*\mu$-almost every $y$. By Section~\ref{sec:rows} it then holds at $y=\Delta x$ for
$\mu$-almost every $x$. If the step from site $0$ to site $1$ stays in the run, then $\Delta x$ stays and $j$ grows by $1$. If it
leaves the run, then $j$ falls from $(\Delta x)_0-1$ to $0$, and $h(\Delta x)$ grows by $(\Delta x)_0$ mod $2^k$. In both cases
\begin{equation}\label{eq:clock}
  \varphi_k(Sx)=\varphi_k(x)+1\pmod{2^k}\qquad\text{for $\mu$-almost every $x$.}
\end{equation}
So $\exp(2\pi\ii\varphi_k/2^k)$ is an eigenfunction for the eigenvalue $\exp(2\pi\ii/2^k)$.

(c) Apply Lemma~\ref{lem:sum} to $\theta=\mu$ itself: $x_0=h(Sx)-h(x)$ mod $2^k$ for $\mu$-almost every $x$. We have
$x_0=a+(b-a)r(x)$. By \eqref{eq:clock} the constant $1$ is a coboundary, so $(b-a)r$ is one. Since $b-a$ is odd, it has an
inverse mod $2^k$, and $r$ is a coboundary.

\emph{The odometer.} The function $(\varphi_{k+1}\bmod2^k)-\varphi_k$ is $S$-invariant by \eqref{eq:clock}, hence constant almost
everywhere. Add constants to $\varphi_2,\varphi_3,\dots$, one after the other, so that $\varphi_{k+1}\equiv\varphi_k$ mod $2^k$ for
all $k$. Then $(\varphi_k)_k$ is a measurable map $\varphi$ from $X$ to the $2$-adic integers with
$\varphi(Sx)=\varphi(x)+1$. The image of $\mu$ is invariant under $z\mapsto z+1$, so it is Haar measure.

\emph{The frequency in case \textup{(i)}.} If $C_*\mu=\mu$, then $\mu(x_0=a)=\mu(x_0=b)=1/2$. By Birkhoff's theorem for
$S$ and $S^{-1}$, $\mu$-almost every $x$ has the frequencies $1/2$ in both directions. \qed

\subsection{Proof of Corollary \ref{cor:main}}
(a) The first statement is clear, since (ii)(b) fails. A weakly mixing measure is ergodic and has no eigenvalue except $1$. If $\mu$ is
ergodic with the eigenvalue $-1$, then $S^2$ is not ergodic for $\mu$. So a totally ergodic measure does not have the
eigenvalue $-1$.

(b) Assume (ii). We show that some measure $\nu$ on $X$ has an ergodic decomposition without atoms. Then there are
uncountably many ergodic measures.

For a measure $\theta$ on $X$, ergodic or not, let $L(\theta)$ be the measure on $X$ that belongs by Section~\ref{sec:rows} to the product $m$
of $\theta$ and the uniform law on $\ab$. It is invariant under $C$. With $e(\theta)=E_\theta[y_0]$, a function $F$ on $X$ has the $L(\theta)$-mean
\[
  e(\theta)^{-1}\,E_\theta\Bigl[\tfrac12\sum_{c\in\ab}\ \sum_{0\le j<y_0}F(S^jE_c(y))\Bigr],
\]
so $L$ is continuous for weak* convergence.

\emph{A fixed point.} Let $\inv$ be the set of measures $\theta$ on $X$ with $C_*\theta=\theta$. It is convex, compact and
not empty. On $\inv$ the mean $e(\theta)$ has the constant value $(a+b)/2$. So $L$ maps $\inv$ into $\inv$ and is affine and
continuous there. By the Markov--Kakutani theorem there is $\nu\in\inv$ with $L(\nu)=\nu$.

\emph{Derivatives of mixtures.} If $\rho=t\zeta+(1-t)\zeta'$ with measures $\rho,\zeta,\zeta'$ on $X$ and $0<t\le1$, then
\begin{equation}\label{eq:mix}
  D_*\rho=\frac{t\,\zeta(B)}{\rho(B)}\,D_*\zeta+\frac{(1-t)\,\zeta'(B)}{\rho(B)}\,D_*\zeta' ,
\end{equation}
and the first weight is positive. This is clear from the definition of $D_*$.

\emph{No atoms.} Suppose that the ergodic decomposition of $\nu$ has atoms, that is, $\nu=\sum_iw_i\xi_i+w'\nu'$ with
finitely or countably many different ergodic $\xi_i$, $w_i>0$, and a measure $\nu'$ whose decomposition has no atoms
($w'$ may be $0$). Each $\xi_i$ has the eigenvalue $-1$, so by Lemma~\ref{lem:lifts}(b) it has exactly two lifts
$\xi_i^+$ and $\xi_i^-$. Moreover $L(\xi_i)=\frac12(\xi_i^++\xi_i^-)$: the product measure is the mean of the copies of $\xi_i$
on the two graphs, and the towers over both graphs have the same mass. Hence
\[
  \nu=L(\nu)=\sum_iw_i\,\frac{2e(\xi_i)}{a+b}\cdot\tfrac12(\xi_i^++\xi_i^-)+(\text{a multiple of }L(\nu')).
\]
An atom of the decomposition of $L(\nu')$ would be an ergodic $\zeta$ with a positive mass. By \eqref{eq:Derg} and
\eqref{eq:mix}, $D_*\zeta$ would be an atom of the decomposition of $D_*L(\nu')=\nu'$. So $L(\nu')$ gives no atoms. The
measures $\xi_i^+,\xi_i^-$ are all different, since $D_*\xi_i^\pm=\xi_i$. So the atoms of $\nu$ are exactly these
measures, with the masses
\[
  \frac{w_i\,e(\xi_i)}{a+b}\le\frac{w_iM}{a+b}<w_i .
\]
So the largest mass of an atom of $\nu$ is smaller than $\max_iw_i$, which is itself. This is a contradiction. \qed

\section{The explicit example}\label{sec:example}

In this section $b=8k$; so $k$ is $b/8$ here, not a depth. We prove Theorem~\ref{thm:example} for odd $k$. The proof does not use Theorem~\ref{thm:main}.

\subsection{The table}
We use the following facts from~\cite[Sections~2 and~3]{P}. There are $24$ symbols, always printed in typewriter type: ten
capitals $\s A,\dots,\s J$, which stand for the letter $b$, and fourteen small letters $\s a,\dots,\s n$, which stand for
the letter $1$. (So the symbol $\s b$ is not the letter $b$.) Let $\pi$ be the map from symbols to $\{1,b\}$. The
substitution $\sigma$ is given by Table~\ref{tab:sigma}, and $\tau(t)$ is $\sigma(t)$ read backwards. Each of $\sigma$ and
$\tau$ maps a capital to a word of length $b$ and a small letter to one symbol.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}l@{\enspace\,}l@{\enspace\,}l@{\enspace\,}l@{\enspace\,}l@{}}
$\s A\to(\s{abcdabcd})^k$ & $\s B\to(\s{fghijkle})^k$ & $\s C\to(\s{CACACACA})^k$ & $\s D\to(\s{BGBGBGBG})^k$ & $\s E\to(\s{HIHIHIHI})^k$\\
$\s F\to(\s{JDJDJDJD})^k$ & $\s G\to(\s{ACACACAC})^k$ & $\s H\to(\s{GBGBGBGB})^k$ & $\s I\to(\s{efghijkl})^k$ & $\s J\to(\s{bcdabcda})^k$\\
\end{tabular}

\medskip
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
$\s a\to\s A$ & $\s b\to\s e$ & $\s c\to\s B$ & $\s d\to\s a$ & $\s e\to\s C$ & $\s f\to\s d$ & $\s g\to\s D$\\
$\s h\to\s m$ & $\s i\to\s E$ & $\s j\to\s n$ & $\s k\to\s F$ & $\s l\to\s f$ & $\s m\to\s b$ & $\s n\to\s c$\\
\end{tabular}
\medskip
\caption{The substitution $\sigma$.}\label{tab:sigma}
\end{table}

The facts are these. The substitutions $\tau\sigma$ and $\sigma\tau$ are primitive. There are sequences $u$ and $v$ of
symbols with $v=\sigma(u)$ and $u=\tau(v)$. So $u$ is a fixed point of $\varrho=\tau\sigma$, and $v$ is a fixed point of
$\sigma\tau$. The sequences $x$ and $y$ of Theorem~\ref{thm:example} are $x=\pi(u)$ and $y=\pi(v)$. So $x$ is smooth, and $\ov x$ and $\ov y$ are
smooth too.

\subsection{Three rows}
Let $\alpha=g_3(1)$ and $\beta=g_3(b)$, and let $\iota$ be the exchange of the third entry of a state. In the definition of
$g_3$ take for $w$ a single letter $c$. Then $|W_0|=1$, $|W_1|=c$ and $|W_2|=c\,s_1$. As $b$ is even, $\beta$ changes only
$s_1$. And $\alpha$ changes $s_1$ and $s_2$, and it changes $s_3$ if and only if $s_1=1$. So $\iota$ commutes with
$\alpha$ and $\beta$, and $\iota^2=\beta^2=1$. Also $\alpha^2=\iota$, since $s_1=1$ before exactly one of the two
crossings. ``First $\alpha$, then $\beta$'' and ``first $\beta$, then $\alpha$'' differ by $\iota$. Hence crossing
$\alpha\beta\alpha\beta$ or $\beta\alpha\beta\alpha$ in a row is the identity, since
$\alpha\beta\alpha\beta=\iota\,\alpha\alpha\beta\beta=\iota^2=1$.

\subsection{Crossing the pieces}\label{sec:pieces}
Let first $z=E_s(\ov x)$. In $\ov x$ a capital stands for $1$ and a small letter for $b$. So put $\gamma_0(t)=\alpha$ for a
capital $t$ and $\gamma_0(t)=\beta$ for a small $t$. Let $\gamma_{n+1}(t)$ be the product of the $\gamma_n(r)$ over the
symbols $r$ of $\tau(t)$ if $n$ is even, and of $\sigma(t)$ if $n$ is odd, in the order of crossing. As $\varrho=\tau\sigma$,
$\gamma_{2m}(t)$ is the crossing map $g_3$ of the word of $\ov x$ that belongs to $\varrho^m(t)$. The table gives the following
list. All maps that are not listed are the identity.

\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{c|l}
$n$ & the maps $\gamma_n(t)$ different from $1$\\
\hline
$1$ & $\alpha$ for $\s a,\s c,\s e,\s g,\s i,\s k$;\quad $\beta$ for $\s b,\s d,\s f,\s h,\s j,\s l,\s m,\s n$\\
$2$ & $\alpha$ for $\s b,\s d,\s n$;\quad $\beta$ for $\s f,\s h,\s j,\s l,\s m$\\
$3$ & $\alpha$ for $\s f,\s j,\s m$;\quad $\beta$ for $\s h,\s l$\\
$4$ & $\alpha$ for $\s h,\s l$\\
$5$ & $\iota$ for $\s B,\s I$\\
$6$ & $\iota$ for $\s c$\\
$7$ & $\iota$ for $\s n$\\
$8$ & $\iota$ for $\s j$\\
$9$ & $\iota$ for $\s B,\s I$
\end{tabular}
\end{center}

For a small letter one looks up one symbol. A capital has the $k$-th power of a word of eight symbols.
\begin{itemize}
\item \emph{$\s C,\dots,\s H$.} This word is the fourth power of a word of two capitals. It gives $\alpha^8=1$ for
$n=1$. Later, capitals have only the maps $1$ and $\iota$, and $\iota$ occurs an even number of times.
\item \emph{$\s A$ and $\s J$.} The word contains $\s a,\s b,\s c,\s d$ twice each. It gives $\beta^8=1$ for $n=1$; $\alpha$
and $\beta$ alternately, eight factors in all, for $n=2$; $\alpha^4=1$ for $n=3$; no factor for $n=4,5,6$; $\iota^2=1$ for
$n=7$; and no factor for $n=8,9$.
\item \emph{$\s B$ and $\s I$.} The word contains $\s e,\dots,\s l$ once each. It gives $\beta^8=1$ for $n=1$; $\alpha$ and
$\beta$ alternately, eight factors in all, for $n=2$; $\beta^4=1$ for $n=3$; $\alpha\beta\alpha\beta$ or
$\beta\alpha\beta\alpha$ for $n=4$, from $\s f,\s h,\s j,\s l$; $\alpha^2=\iota$ for $n=5$, from $\s h,\s l$, and the
$k$-th power is $\iota^k=\iota$ because $k$ is odd; no factor for $n=6,7,8$; and $\iota^k=\iota$ for $n=9$, from $\s j$.
\end{itemize}
Only the last item uses that $k$ is odd. From $n=5$ on the list has period $4$. Reading the words backwards changes nothing
in this argument. In particular $\gamma_8=\gamma_{12}$, with
\begin{equation}\label{eq:gamma8}
  \gamma_8(\s j)=\iota\quad\text{and}\quad\gamma_8(t)=1\text{ for }t\ne\s j .
\end{equation}
As $\gamma_{12}(t)$ is the product of the $\gamma_8(r)$ over the symbols $r$ of $\varrho^2(t)$, we get
\begin{equation}\label{eq:parity}
  \text{the number of symbols $\s j$ in $\varrho^2(t)$ is odd for $t=\s j$ and even for all other $t$.}
\end{equation}

\subsection{One more bit}
Let $c_i\in\Z/2$ be the number of symbols $\s j$ in $u_0\dots u_{i-1}$ mod $2$, and put $\hat u=(u_i,c_i)_{i\ge0}$. On the
$48$ pairs $(t,\epsilon)$, $\epsilon\in\Z/2$, define a substitution $\omega$: $\omega(t,\epsilon)$ is the word
$\varrho^2(t)$ in which each symbol carries the bit $\epsilon$ plus the number of symbols $\s j$ before it in
$\varrho^2(t)$. Since $u=\varrho^2(u)$, \eqref{eq:parity} gives $\omega(\hat u)=\hat u$. The map
$\Phi(t,\epsilon)=(t,\epsilon+1)$ commutes with $\omega$.

\begin{lemma}\label{lem:primitive}
The substitution $\omega$ is primitive.
\end{lemma}

\begin{proof}
The symbol $\s D$ occurs in $u$, so $v$ contains $\sigma(\s D)=(\s{BGBGBGBG})^k$, hence $\s{GBG}$. So $u$ contains
$\tau(\s G)\tau(\s B)\tau(\s G)=(\s{CACACACA})^k(\s{elkjihgf})^k(\s{CACACACA})^k$. So $p\,\s C$ occurs in $u$, where
$p=\s{CA}(\s{elkjihgf})^k$. The word $p$ begins with $\s C$ and contains $\s j$ exactly $k$ times, an odd number.

As $\varrho$ is primitive, $p\,\s C$ occurs in $\varrho^{2n}(t)$ for every $t$ and all large $n$. By \eqref{eq:parity} and
induction on $n$, each symbol of $\omega^n(t,\epsilon)$ carries the bit $\epsilon$ plus the number of symbols $\s j$ before it
in $\varrho^{2n}(t)$. So
$\omega^n(t,\epsilon)$ contains both $(\s C,0)$ and $(\s C,1)$, for all large $n$ and all $(t,\epsilon)$. For all large
$n'$ and each symbol $t'$, $\omega^{n'}(\s C,0)$ contains $(t',0)$ or $(t',1)$, and
$\omega^{n'}(\s C,1)=\Phi\,\omega^{n'}(\s C,0)$ contains the other one. So $\omega^{n+n'}(t,\epsilon)$ contains all $48$
pairs.
\end{proof}

\subsection{End of the proof of Theorem \ref{thm:example}}
Let $V(t,\epsilon)$ be the lowest of the three rows below the word of $\ov x$ that belongs to $\varrho^4(t)$, started in the
state $s$ if $\epsilon=0$ and in $\iota s$ if $\epsilon=1$. Since $u=\varrho^4(u)$, and by \eqref{eq:gamma8}, the state
before the piece of $u_i$ is $s$ if $c_i=0$ and $\iota s$ if $c_i=1$. Hence $z=V(\hat u)$, by \eqref{eq:cross} for one-sided
sequences. Changing the last entry of the state exchanges the letters of the lowest row and changes nothing else. So
$V(\Phi(t,\epsilon))$ is the exchange of $V(t,\epsilon)$, and $\ov z=V(\Phi\hat u)$.

The sequence $\hat u$ is a fixed point of the primitive substitution $\omega$, and $\Phi\hat u$ is another, since
$\omega(\Phi\hat u)=\Phi\,\omega(\hat u)=\Phi\hat u$. All fixed points of a primitive substitution have the same factors, so
$z$ and $\ov z$ have the same factors. As the image of $\hat u$ under $V$, $z$ is morphic and linearly recurrent, its words
have uniform frequencies, and the set $Y_z$ of two-sided sequences whose factors all occur in $z$ carries exactly one
invariant probability measure~\cite{DHS,Queffelec}. This measure is ergodic. Its image under the exchange lives on the same
set, so it is the same measure. The frequency of $b$ in $z$ is therefore the frequency of $b$ in $\ov z$, that is, of $1$
in $z$. So it is $1/2$. Finally $\Delta^3(z)=\ov x$ is smooth, so $z$ is smooth. As $z$ is linearly
recurrent, every element of $Y_z$ is a limit of shifts $S^{n_i}z$ with $n_i\to\infty$. Its derivatives are limits of the
derivatives of $z$ in the same way, so it lies in $X$.

\emph{The sequence $\ov y$.} Here $v=\sigma\tau(v)$ takes the place of $u$, and $\sigma$ and $\tau$ exchange their places.
The list of Section~\ref{sec:pieces} is the same, as the order inside the words did not matter. Instead of $p\,\s C$ take
$p'\s A$ with $p'=\s{AC}(\s{fghijkle})^k$. It occurs in $v$: the symbol $\s D$ occurs in $v$, so $\s{GBG}$ occurs in $u$ and
$\sigma(\s G)\sigma(\s B)\sigma(\s G)$ in $v$. The rest is unchanged. \qed

\subsection{The sequence of Mitchell, Walton and Whittaker}
For a two-sided sequence $w$ over $\{1,b\}$ and a letter $c$, the staggered substitution $\varrho_c(w)$ of~\cite[Section~2.3]{MWW2} replaces $w_i$ by a
run of length $w_i$, with the letter $c$ for even $i$ and $\ov c$ for odd $i$, and the run number $0$ begins at site $0$. So
$\varrho_c=E_c$. Let $z^*$ be their sequence called $z$ \cite[Section~3]{MWW2}. It satisfies
$z^*=\varrho_1(\varrho_b(z^*))$ and $z^*_0=1$.

\begin{proposition}\label{prop:same}
Let $b=8k$, $k\ge1$. The right half $(z^*_i)_{i\ge0}$ is the sequence $y$, and the right half of $\varrho_1^4(z^*)$ is
$E_{(1,1,1)}(\ov x)$. So for odd $k$ the subshift of \cite[Theorem~5.1]{MWW2} and its measure are those of
Theorem~\ref{thm:example} for $z=E_{(1,1,1)}(\ov x)$.
\end{proposition}

\begin{proof}
The right half of $E_c(w)$ depends only on the right half of $w$. Let $y'$ and $x'$ be the right halves of $z^*$ and of
$E_b(z^*)$. Then $x'=E_b(y')$ and $y'=E_1(x')$. So $x'$ starts with $b$, $\Delta x'=y'$ starts with $1$, and
$\Delta^2x'=x'$. As there is only one such sequence, $x'=x$ and $y'=y$. Next, $\ov x$ starts with $1$ and has the derivative $y$,
so $E_1(y)=\ov x$. Hence the right half of $\varrho_1^4(z^*)$ is $E_{(1,1,1,1)}(y)=E_{(1,1,1)}(\ov x)$. By
\cite[Theorem~5.1]{MWW2} the subshift of $\varrho_1^4(z^*)$ is minimal. It contains the subshift of the right half,
so the two are equal.
\end{proof}

This agrees with the numbers. The table in \cite[Section~4.1]{MWW2} has the frequency $0.5350314345$ of the letter $1$ for
$b=8$, and \cite{P} has $0.464968565494\ldots$ for the letter $b$ in~$x$. The convergence to $1/2$ in Theorem~\ref{thm:example}
is slow: for $b=8$ the share of the letter $b$ in the first $6\cdot10^7$ letters of $E_{(1,1,1)}(\ov x)$ is still about
$0.521$.

\begin{remark}\label{rem:mux}
\emph{The dichotomy at work.} For odd $k$ there is also a proof of (i) over $\{1,b\}$ that does not show the symmetric
measure. Let $\mu_x$ be the only measure on the set of two-sided sequences whose factors all occur in $x$. It is not invariant under $C$,
because $b$ has mass less than $1/2$. But $\ii=\exp(2\pi\ii/4)$ is not an eigenvalue of $\mu_x$, and so
Corollary~\ref{cor:main}(a) gives another ergodic measure on $X$, one that is invariant under $C$. The proof is
in~\cite[Proposition~10]{Note}. For even $k$ this argument gives nothing, because $\mu_x$ then has all the eigenvalues
$\exp(2\pi\ii/2^r)$. Also, no finite number of rows below $x$ or $\ov x$ then gives a symmetric
measure~\cite[Section~7]{Note}.
\end{remark}

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} This paper is a rewritten version of part of a note~\cite{Note} in the author's public repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/structure/odometer-dichotomy} (first commit \texttt{22f79a9}, dated 23 December 2026, 07:14
UTC). That first version has Theorem~\ref{thm:main}, Corollary~\ref{cor:main} and Theorem~\ref{thm:example} with the proofs
given here. Version 1.1 (commit \texttt{20fa8d4}, 23 December 2026) added a proposition that is not part of this paper.
Section~\ref{sec:mww} and Proposition~\ref{prop:same} are new in this paper. The folder also has a program that tests small cases of
Lemma~\ref{lem:div}, the list in Section~\ref{sec:pieces} for $b=8,24,40,56$, and the primitivity of $\omega$ for
$b=8,24$. The proofs do not depend on it.

\emph{Use of AI.} The result was discovered with AI research tools, directed by the author. The text of this paper was written
mainly by AI tools.

\emph{Checks.} The status paragraph of the note reports the following. The note without the explicit example was read line by
line by an independent blind AI reader, who found no error in the stated theorems; the repairs of wording and credit that
this reader asked for were made. Theorem~\ref{thm:example} was found and proved by a second AI reader. It was read line by
line by one further AI reader, who had first written out a proof, knowing the statement and the opening lines of the steps,
and who found no error. All these readers were AI systems, not people. Proposition~\ref{prop:same} was also compared by
a program on the first $200\,000$ letters for $b=8,16,24,40$. A further blind AI referee
read the present text, rebuilt every proof and found no gap. The repairs this referee asked for, in the comparison of
Section~\ref{sec:mww}, in wording and in notation, were made.
No person has checked the proof line by line, and there has been no peer review by a journal.

\emph{Formal proof.} The folder \path{lean} of the same repository has a Lean~4 proof of the main results over the alphabet
$\{1,2\}$ only: Theorem~\ref{thm:main} with the frequency $1/2$ and the odometer, and Corollary~\ref{cor:main}, all for
$a=1$, $b=2$. The main theorems are \texttt{dichotomy} and \texttt{odometer} in \path{OdMain.lean} and
\texttt{theorem\_one} in \path{OdEig.lean}. Not covered are all other alphabets, and so neither Theorem~\ref{thm:main}
in its general form nor Theorem~\ref{thm:example}. Proposition~\ref{prop:same} and Remark~\ref{rem:mux} are not covered
either. According to the records in \path{lean/README.md}, these proofs are checked by Lean's kernel and use only Lean's three
standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The Lean files were written with AI tools
too. A clean rebuild of the whole project has not been done yet: the files were checked in pieces, with parts of the build
reused from earlier runs.

\emph{Reading.} The author has read the abstract and the introduction, and relies on the AI referees for the rest and, over
$\{1,2\}$, on the formal proof. The author's ORCID is
\href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.

\end{document}